\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amssymb,mathtools}
\usepackage[margin=2.7cm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\C}{\mathbb C}
\newcommand{\q}[1]{\guillemotleft\,#1\,\guillemotright}
\newcommand{\leanrepo}{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main}

\title[Kostant's tori in apposition]{Kostant's tori in apposition:\\ the Borel subgroups through $T'$ are opposite\\ to the defining Borel subgroup}
\author{Michel Hua}
\address{Independent researcher, Paris, France}
\email{michel@commutator.io}
\thanks{ORCID 0009-0002-8304-0683.}
\date{22 November 2026; revised 23 and 24 November, 3, 12 and 13 December 2026}

\begin{document}
\emergencystretch=2em
\begin{abstract}
On 22 October 1969 Grothendieck wrote to Kostant about pairs of maximal tori $T$, $T'$ of a complex simple adjoint group in apposition, $T'$ being the centraliser of a cyclic element. Choosing Borel subgroups $B \supset T$ and $B' \supset T'$, he asked whether, for some or for all such choices, $B$ and $B'$ are in general position. When $B$ is the Borel subgroup whose simple roots define the cyclic element, the answer is yes, in every type and for all $|W|$ Borel subgroups through $T'$: every one of them is opposite to $B$, and also to the opposite Borel subgroup $B^-$. For an arbitrary Borel subgroup through $T$ it is not: already in type $A_3$ a Borel subgroup through $T$ and one through $T'$ can fail to be opposite (Remark~\ref{rem:other}). The proof takes a few lines from two published facts: $\operatorname{Lie}T'$ contains an element of $f + \mathfrak b$ with $f$ a principal nilpotent of $\mathfrak b^-$ (Kostant), and a Borel subalgebra containing such an element is opposite to $\mathfrak b$ (an argument of B\u{a}libanu's). We give it in full, self-contained. In type $A$ the element of $f+\mathfrak b$ is the inverse of the cyclic element, and the statement becomes the transversality of the flags stable under a cyclic weighted shift, which we prove directly and formalise in Lean~4 with Mathlib, together with the flag forms in types $B$, $C$ and $D$. A computation modulo primes checks types $B_2$ to $B_7$ independently. For Grothendieck's second question, on a distinguished conjugacy class of quadruples invariant under the exterior automorphisms, the answer is no in type $A_{2l}$, where the exterior automorphism fixes no class, with the arithmetic of the proof formalised in Lean; in the other types we computed, in rank at least $2$, a construction with the Coxeter plane gives a canonical pair of invariant classes, exchanged by the sign of $e_{-\theta}$. This second part is conditional on a description of $N(T)\cap N(T')$ that no specialist has checked.
\end{abstract}
\maketitle

\section{The letter}\label{sec:letter}

Folder~123 of the Montpellier fonds, headed \emph{Autour de Kostant}, contains on pages 21 and 22 a letter from Grothendieck to Kostant dated 22 October 1969. The letter refers to Kostant's 1959 paper on the principal three-dimensional subgroup \cite{kostant}, which attaches to a complex simple Lie algebra $\mathfrak g$ with Cartan subalgebra $\mathfrak t$ and a choice of simple roots $\alpha_1,\dots,\alpha_\ell$ the \emph{cyclic elements}
\[
E' = \sum_{i=1}^{\ell} c_i\, e_{\alpha_i} + c_0\, e_{-\theta}, \qquad c_0,\dots,c_\ell \in \C^{\times},
\]
where $\theta$ is the highest root. Such an element is regular semisimple \cite[Thm~6.7]{kostant} (Kostant takes $c_0 = 1$ and writes $\psi$ for $\theta$; the general case follows by rescaling, see Section~\ref{sec:checks}), and only when all the $c_i$ are nonzero \cite[Thm~1.2]{kostant2010}, so its centraliser $T'$ is a maximal torus. Theorem~6.7 also says that $\operatorname{Lie}T'$ is orthogonal to $\mathfrak t$ for the Killing form, and that it is stable under the principal element $P = \exp(2\pi i\rho^\vee/h)$ (Kostant's $P_0$, with $s = h$), with eigenvalues $e^{2\pi i k_j/h}$, the $k_j$ being the exponents. Kostant defines \cite[p.~1018]{kostant}: a Cartan subalgebra $\mathfrak h'_1$ is \emph{in apposition} to a Cartan subalgebra $\mathfrak h_1$ with respect to a principal element $P \in G$ if (1) $\mathfrak g^P = \mathfrak h_1$ and (2) $\mathfrak h'_1$ is stable under $P$ and the eigenvalues of $P$ on $\mathfrak h'_1$ include a primitive $h$-th root of unity, $h$ being the order of a principal element (Kostant writes $s$). By his Theorem~6.7, the centraliser $\operatorname{Lie}T'$ of a cyclic element is in apposition to $\mathfrak t = \operatorname{Lie}T$ with respect to $P = \exp(2\pi i\rho^\vee/h)$, and by his Theorem~7.3 any two such triples $(P_1, \mathfrak h_1, \mathfrak h'_1)$, $(P_2, \mathfrak h_2, \mathfrak h'_2)$ are conjugate under $G$ \cite[p.~1018]{kostant}; so every pair of Cartan subalgebras in apposition is conjugate to $(\mathfrak t, \operatorname{Lie}T')$, and the term is Kostant's as well as the letter's. The element $P$ acts on $\operatorname{Lie}T'$ as a Coxeter element: this is in Section~8 of Kostant's paper, which we did not read beyond page~1027, and we cite it from Brillon and Schechtman \cite[Thm~1.4]{brillon} and Kostant's later paper \cite[Thm~1.3]{kostant2010}; on page~1027, Corollary~8.6 says that a regular element of $G$ has order at least $h$, with equality exactly for the principal elements. We read pages 1013--1015, 1018 and 1027 of Kostant's paper (Theorem~6.7, the definition of apposition, Theorem~7.3, Corollary~8.6); Guest and Ho \cite[\S3--5]{guestho} give a concordant account. Let $G$ be the adjoint group, $h$ its Coxeter number, $W$ its Weyl group.

The letter asks, in the words of the page, whether for some or for all such quadruples $(T,B,T',B')$ the Borel subgroups $B$ and $B'$ are \q{in general position}, and whether there is a \emph{distinguished} conjugacy class of quadruples. It also states, without proof, that the quadruples form $|W|^2/(h\,z\,\varphi(h))$ conjugacy classes, $z$ being the order of the centre of the simply connected cover. The count follows from standard theory and is derived in our note on open problems \cite{problems}, problem \texttt{p:kostant}; we do not repeat it here.

Two Borel subgroups are in general position, or opposite, when their relative position is the longest element $w_0$ of $W$, that is, when $B \cap B'$ is a maximal torus. This article answers the first question in every type when $B$ is the Borel subgroup whose simple roots define the cyclic element (Section~\ref{sec:general}); for the other Borel subgroups through $T$ the answer is no in general (Remark~\ref{rem:other}). The statement is a short consequence of published results, which we did not find put together (Section~\ref{sec:literature}). Sections~\ref{sec:statement}--\ref{sec:classical} give the explicit form of the statement for the classical groups, as the transversality of flags, with direct proofs formalised in Lean; Section~\ref{sec:checks} reports the computations, and Section~\ref{sec:second} the second question of the letter.

\section{The answer in every type}\label{sec:general}

Let $\mathfrak g$ be a complex simple Lie algebra of rank $\ell$, $\mathfrak t \subset \mathfrak b$ a Cartan and a Borel subalgebra, $R^+$ the positive roots, $\alpha_1,\dots,\alpha_\ell$ the simple roots, $\theta = \sum n_i\alpha_i$ the highest root, $e_\alpha$ a root vector for each root $\alpha$, $\mathfrak n = \bigoplus_{\alpha>0}\mathfrak g_\alpha$, and $\mathfrak b^-$ the opposite Borel subalgebra. Let $G$ be the adjoint group, $B$, $B^-$, $T$ the subgroups with Lie algebras $\mathfrak b$, $\mathfrak b^-$, $\mathfrak t$, and $U$ the unipotent radical of $B$. Let $\rho^\vee \in \mathfrak t$ be the element with $\alpha_i(\rho^\vee) = 1$ for all $i$, so that $\alpha(\rho^\vee)$ is the height of $\alpha$; the height of $\theta$ is $h-1$.

\begin{theorem}\label{thm:general}
Let $c_0,\dots,c_\ell$ be nonzero, $E' = \sum_{i\ge1} c_i e_{\alpha_i} + c_0 e_{-\theta}$, and $T'$ the maximal torus with Lie algebra the centraliser $\mathfrak t'$ of $E'$. Every Borel subgroup $B' \supset T'$ is opposite to $B$, and also to $B^-$: the intersections $B \cap B'$ and $B^- \cap B'$ are maximal tori.
\end{theorem}

The proof rests on two lemmas. Grade $\mathfrak g$ by the height modulo $h$: $\mathfrak g_j$ ($j \in \mathbb Z/h$) is the sum of the root spaces $\mathfrak g_\alpha$ with $\alpha(\rho^\vee) \equiv j$, together with $\mathfrak t$ for $j = 0$. It is the eigenspace decomposition of $\operatorname{Ad}P$, $P = \exp(2\pi i\rho^\vee/h)$, for the eigenvalues $\zeta^j$, $\zeta = e^{2\pi i/h}$. Heights lie between $-(h-1)$ and $h-1$, so $\mathfrak g_1$ is spanned by the $e_{\alpha_i}$ and $e_{-\theta}$, and $\mathfrak g_{-1}$ by the $e_{-\alpha_i}$ and $e_{\theta}$.

\begin{lemma}\label{lem:dual}
The Cartan subalgebra $\mathfrak t'$ contains an element $y = \sum_{i\ge1} c'_i e_{-\alpha_i} + c'_0 e_\theta$ with $c'_1,\dots,c'_\ell$ all nonzero.
\end{lemma}
\begin{proof}
Since $E' \in \mathfrak g_1$, $\operatorname{Ad}P(E') = \zeta E'$, so $\operatorname{Ad}P$ preserves the centraliser $\mathfrak t'$, which splits as $\bigoplus_j (\mathfrak t' \cap \mathfrak g_j)$. The Killing form $K$ is invariant under $\operatorname{Ad}P$, so $K(\mathfrak g_i, \mathfrak g_j) = 0$ unless $i + j \equiv 0$; it is nondegenerate on the Cartan subalgebra $\mathfrak t'$, so it pairs $\mathfrak t'\cap\mathfrak g_1$ and $\mathfrak t'\cap\mathfrak g_{-1}$ nondegenerately. The first contains $E' \neq 0$, so the second contains some $y \neq 0$, of the stated form; it is semisimple, being in $\mathfrak t'$. Suppose $c'_i = 0$ for some $i \ge 1$. Let $\varpi_i^\vee \in \mathfrak t$ be the fundamental coweight, $\alpha_j(\varpi_i^\vee) = \delta_{ij}$, and $\lambda = h\varpi_i^\vee - \rho^\vee$. Then $(-\alpha_j)(\lambda) = 1$ for $j \neq i$ and $\theta(\lambda) = h n_i - (h-1) > 0$, so $y$ lies in the sum of the root spaces $\mathfrak g_\beta$ with $\beta(\lambda) > 0$, a nilpotent subalgebra. Then $y$ is nilpotent and semisimple, hence $0$, a contradiction.
\end{proof}

Kostant gives such an element explicitly \cite[Thm~6.7]{kostant}: for $c_0 = 1$ and $\theta = \sum q_i\alpha_i$, the element $\tilde z_0 = \sum_{i\ge1}(q_i/c_i)\,e_{-\alpha_i} + e_\theta$ commutes with $z_0 = E'$, and $\mathfrak g^{z_0} = \mathfrak g^{\tilde z_0}$; it is the eigenvector of $P$ on $\mathfrak t'$ for the exponent $h-1$. The proof above avoids computing the coefficients, and gives the case $c_0 \neq 1$ directly.

\begin{lemma}\label{lem:opposite}
Let $\mathfrak b'$ be a Borel subalgebra containing an element $y \in \sum_{i\ge1} c'_i e_{-\alpha_i} + \mathfrak b$ with all $c'_i \neq 0$. Then $\mathfrak b'$ is opposite to $\mathfrak b$.
\end{lemma}
\begin{proof}
By the Bruhat decomposition, $\mathfrak b' = \operatorname{Ad}(u\dot w)\mathfrak b$ for some $u \in U$ and some $w \in W$ with representative $\dot w$. Write $u = \exp X$ with $X \in \mathfrak n$. For a positive root $\alpha$, $[\mathfrak g_\alpha, \mathfrak g_{-\alpha_i}]$ lies in $\mathfrak t$ or in $\mathfrak g_{\alpha-\alpha_i}$ with $\alpha - \alpha_i$ positive, so $\operatorname{ad}X$ maps each $e_{-\alpha_i}$ into $\mathfrak b$, and $\mathfrak b$ into $\mathfrak n$. Hence $y' = \operatorname{Ad}(u^{-1})y$ lies again in $\sum c'_i e_{-\alpha_i} + \mathfrak b$, with the same components on the $\mathfrak g_{-\alpha_i}$. But $y' \in \operatorname{Ad}(\dot w)\mathfrak b = \mathfrak t \oplus \bigoplus_{\beta\in w(R^+)}\mathfrak g_\beta$, so $-\alpha_i \in w(R^+)$ for every $i$. Then $w^{-1}$ sends every simple root, hence every positive root, to a negative root, and $w = w_0$. So $\mathfrak b' = \operatorname{Ad}(u)\,\mathfrak b^-$, and $\mathfrak b \cap \mathfrak b' = \operatorname{Ad}(u)(\mathfrak b \cap \mathfrak b^-) = \operatorname{Ad}(u)\,\mathfrak t$ is a Cartan subalgebra.
\end{proof}

This is the argument of B\u{a}libanu \cite[Lemma~4.5]{balibanu}, who states it for the Kostant slice $f + \mathfrak g^e$; her proof uses only that the element lies in $f + \mathfrak b$ with nonzero components on the negative simple root spaces.

\begin{proof}[Proof of Theorem~\ref{thm:general}]
The Lie algebra $\mathfrak b'$ of $B'$ contains $\mathfrak t'$, hence the element $y$ of Lemma~\ref{lem:dual}, and Lemma~\ref{lem:opposite} applies. For $B^-$, exchange the roles of $\mathfrak b$ and $\mathfrak b^-$: $E'$ itself lies in $\sum c_i e_{\alpha_i} + \mathfrak b^-$ with all $c_i \neq 0$, and Lemma~\ref{lem:opposite} for $\mathfrak b^-$ applies to $E'$. Two Borel subgroups whose Lie algebras meet in a Cartan subalgebra meet in a maximal torus.
\end{proof}

\begin{remark}\label{rem:flag}
In terms of the flag variety, the $|W|$ fixed points of $T'$ on $G/B$ all lie in the big cell $Bw_0B/B$, and also in the big cell $B^-B/B$. The condition on the $c_i$ is necessary: if some $c_i$ vanishes, $E'$ is nilpotent (the argument of Lemma~\ref{lem:dual} applies to it) and has no centraliser torus of this kind.
\end{remark}

\begin{remark}\label{rem:other}
Theorem~\ref{thm:general} fixes $B$, the Borel subgroup whose simple roots define $E'$; for another Borel subgroup through $T$ the conclusion can fail, already in type $A_3$ (Example~2.3 of \cite{alderliefste01515}, checked in Lean as \href{\leanrepo/Literature/RepresentationTheory/Alderliefste2612_01515OppositeBorels.lean}{\texttt{smallFailure\_not\_areOpposite}}).
\end{remark}

In the rest of the article we make the statement explicit for the classical groups, where it becomes a statement about flags of subspaces stable under a matrix, with elementary proofs that do not use Lemma~\ref{lem:opposite}. In type $A$ the element $y$ of Lemma~\ref{lem:dual} is, up to a scalar, the inverse of $E'$: it is the weighted shift $S$ of Section~\ref{sec:proof}.

\section{Statement}\label{sec:statement}

Let $n \geq 1$ and $V = \C^n$ with basis $e_0,\dots,e_{n-1}$ and coordinates $x_0,\dots,x_{n-1}$, indices taken modulo $n$. The group is $\PGL_n(\C)$, the torus $T$ is the diagonal one and $B$ the stabiliser of the standard flag
\[
F_m = \langle e_0,\dots,e_{m-1}\rangle, \qquad 0 \leq m \leq n.
\]
The simple root vectors are $E_{i,i+1}$ for $0 \leq i \leq n-2$ and the vector of the lowest root is $E_{n-1,0}$, so a cyclic element is
\[
(E'x)_i = c_i\, x_{i+1} \qquad (0 \leq i \leq n-1,\ c_i \neq 0).
\]
Then $E'^{\,n} = (c_0\cdots c_{n-1})\cdot 1$: the eigenvalues of $E'$ are the $n$ distinct $n$-th roots of $c_0\cdots c_{n-1}$, and $E'$ is regular semisimple. The torus $T'$ is its centraliser modulo scalars. A Borel subgroup contains $T'$ exactly when it stabilises a complete flag $0 = V_0 \subset V_1 \subset \dots \subset V_n = V$ of $T'$-stable subspaces, and these are the flags of $E'$-stable subspaces; there are $n! = |W|$ of them. The flag $V_\bullet$ is opposite to $F_\bullet$ when $V_k \cap F_{n-k} = 0$ for all $k$, which is the general position of the two Borel subgroups.

\begin{theorem}\label{thm:main}
Let $c_0,\dots,c_{n-1}$ be nonzero complex numbers and $E'$ as above. For every $E'$-stable subspace $W \subseteq V$ of dimension $k$, $W \cap F_{n-k} = 0$. Consequently every Borel subgroup $B'$ containing $T'$ is in general position with $B$, and $B\cap B'$ is a maximal torus.
\end{theorem}

Up to conjugacy every pair of tori in apposition in $G=\PGL_n(\C)$ is of this form, by the description of tori in apposition recalled in Section~\ref{sec:letter}, and $B$ is the Borel subgroup whose simple roots define $E'$. The other Borel subgroups through $T$, the stabilisers of the coordinate flags in another order, are not covered: Remark~\ref{rem:other} gives one, for $n = 4$, that is not opposite to a Borel subgroup through $T'$. Theorem~\ref{thm:main} is the case $A_{n-1}$ of Theorem~\ref{thm:general}, with a proof by linear algebra; it also says more, that every $E'$-stable subspace, not only the terms of a flag, is transverse to the standard flag.

\section{Proof by a weighted shift}\label{sec:proof}

Define $S\colon V \to V$ by $(Sx)_j = x_{j-1}/c_{j-1}$, indices modulo $n$. It moves every coordinate up by one place, dividing by the weight.

\begin{lemma}\label{lem:inv}
$S E' = \mathrm{id}$. Hence every $E'$-stable subspace $W$ is $S$-stable.
\end{lemma}
\begin{proof}
$(SE'x)_j = (E'x)_{j-1}/c_{j-1} = c_{j-1}x_j/c_{j-1} = x_j$. The restriction of $E'$ to $W$ is injective, therefore bijective since $W$ is finite-dimensional, and $S|_W$ is its inverse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $W$ be $E'$-stable of dimension $k$ and let $v \in W \cap F_{n-k}$ be nonzero. Let $p$ be the largest index with $v_p \neq 0$. Since $v \in F_{n-k}$ we have $p \leq n-k-1$, hence $p + k \leq n-1$.

For $0 \leq r \leq k$ the vector $S^r v$ vanishes in all coordinates above $p+r$ and has a nonzero coordinate at $p+r$: each application of $S$ moves the support up by one place, and no index wraps around because $p+r \leq n-1$. So the vectors $v, Sv, \dots, S^k v$ have distinct highest nonzero coordinates, and are linearly independent. They lie in $W$ by Lemma~\ref{lem:inv}, and there are $k+1$ of them in a space of dimension $k$. This is a contradiction, so $v = 0$.

For the consequence, apply this to each term $V_k$ of a flag of $E'$-stable subspaces. Two Borel subgroups with opposite flags meet in a maximal torus.
\end{proof}

The proof needs only that $E'$ is invertible with a weighted shift as inverse, and it works over any field. The operator $S$ is $(c_0\cdots c_{n-1})^{-1}E'^{\,n-1}$; in the Lie algebra it lies in $\sum_i c_i^{-1}E_{i+1,i} + \mathfrak b$, and it is the element $y$ of Lemma~\ref{lem:dual}. The hypothesis on the $c_i$ is necessary: for $n=2$ and $c_1 = 0$ the only stable line is $\langle e_0\rangle = F_1$, which is not opposite to $F_1$.

\section{A second proof by Vandermonde determinants}\label{sec:vandermonde}

Let $\mu$ be an eigenvalue of $E'$, so $\mu^n = c_0\cdots c_{n-1}$. The equation $E'x = \mu x$ reads $x_{i+1} = \mu x_i / c_i$, so an eigenvector is $x_j = d_j\,\mu^j$ with $d_j = (c_0\cdots c_{j-1})^{-1}$ (and $d_0 = 1$), the weights $d_j$ not depending on $\mu$. A flag of $E'$-stable subspaces is spanned, step by step, by the eigenvectors for $\mu_{s_1},\dots,\mu_{s_n}$ in some order. The subspace $V_k$ spanned by those of a set $S$ of $k$ eigenvalues meets $F_{n-k}$ trivially exactly when the $k \times k$ matrix of the last $k$ coordinates of these eigenvectors is invertible. Its determinant is
\[
\prod_{j=n-k}^{n-1} d_j \cdot \prod_{s \in S}\mu_s^{\,n-k} \cdot \prod_{s<s' \in S}(\mu_{s'}-\mu_s),
\]
a Vandermonde determinant times nonzero factors, and it is nonzero because the $\mu_s$ are distinct.

This is the argument that comes first to mind. The note on open problems used it to check $A_2$ by hand, where all $36$ pairs are opposite. We formalised the first proof because it needs no eigenvalues.

\section{Formalisation}\label{sec:lean}

The statement is the definition \texttt{KostantOppositeTypeA}~$n$ in \href{\leanrepo/OpenProblems/AbelianVarieties.lean}{\nolinkurl{OpenProblems/\allowbreak AbelianVarieties.lean}}: for every $c$ with all $c_i \neq 0$ and every complete flag $V_\bullet$ of $E'$-stable subspaces of $\C^n$ (with $\dim V_k = k$), a vector of $V_k$ whose coordinates of index $\geq n-k$ vanish is zero. The theorem \texttt{Grothendieck.\allowbreak Folder123Kostant\allowbreak Opposite.\allowbreak kostantOppositeTypeA} proves it for every $n$ in \href{\leanrepo/Grothendieck/RepresentationTheory/Folder123KostantOpposite.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123\allowbreak KostantOpposite.lean}}, with Lean v4.36.0 and Mathlib; the lemmas follow Section~\ref{sec:proof} (\texttt{shiftInv\_\allowbreak cyclicElement}, \texttt{shiftInv\_\allowbreak mem}, \texttt{opposite}). The command \texttt{\#print axioms} lists only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The translation from flags to Borel subgroups is formalised on rational points, in \href{\leanrepo/Grothendieck/RepresentationTheory/Folder123KostantBorel.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123KostantBorel.lean}}. Over a field $K$, the Borel subgroup of a complete flag $V_\bullet$ of $K^n$ is taken to be its stabiliser in $\mathrm{GL}_n(K)$; that of $F_\bullet$ is the upper triangular group $B$ (\texttt{mem\_borel\_iff}), and a subgroup is opposite to $B$ (\texttt{IsOpposite}) if it is $bB^-b^{-1}$ for some $b \in B$, where $B^-$ stabilises the opposite flag $F^-_k = \langle e_{n-k},\dots,e_{n-1}\rangle$. The stabiliser of $V_\bullet$ is opposite to $B$ if and only if $V_k \cap F_{n-k} = 0$ for all $k$ (\texttt{isOpposite\_stab\_iff}, by the big cell: the lines $V_{n-j} \cap F_{j+1}$ give the columns of an upper unitriangular $b$ with $V_\bullet = bF^-_\bullet$). Over $\C$, the stabiliser of a flag contains the centraliser $T'$ of $E'$ in $\mathrm{GL}_n(\C)$ if and only if the flag is $E'$-stable (\texttt{le\_stab\_iff}: $e_0$ is a cyclic vector of $E'$, so a matrix commuting with $E'$ is a polynomial in $E'$). Together with Theorem~\ref{thm:main} this proves the type $A$ case of Theorem~\ref{thm:general} on the points of $\mathrm{GL}_n(\C)$ (\texttt{borel\_through\_torus\_isOpposite}). What stays outside Lean is that every Borel subgroup is the stabiliser of a complete flag, a statement about group schemes: for $\mathrm{GL}_n$ over an algebraically closed field it is proved in the Tau Ceti library, but the pinned Tau Ceti commit (\texttt{0642eae}) does not compile against our Mathlib, so nothing imports it. The passage from $\mathrm{GL}_n$ to $\PGL_n$, which has the same Borel subgroups modulo the centre, is argued here.

The flag forms in types $B$, $C$ and $D$, type $D$ in full, and their translation to Borel subgroups on rational points, are formalised in Section~\ref{sec:classical}, and the arithmetic of Theorem~\ref{thm:odd}, on the second question, in Section~\ref{sec:second}.

\section{The classical types}\label{sec:classical}

Let now $N = 2n$ or $2n+1$ and $V = \C^N$ with basis $e_0,\dots,e_{N-1}$, the bilinear form pairing $e_i$ with $e_{N-1-i}$ (alternating for $\mathrm{Sp}_{2n}$, symmetric for $\mathrm{SO}_{2n+1}$ and $\mathrm{SO}_{2n}$), $T$ the diagonal torus and $B$ the upper triangular Borel subgroup, which stabilises the standard flag $F_\bullet$. The cyclic element $E'$ is the sum of the root vectors of the simple roots and of the lowest root with nonzero coefficients $a_0,\dots,a_n$, written out as a matrix in the file cited below; it lies in $\mathfrak{sp}_{2n}$, $\mathfrak{so}_{2n+1}$, $\mathfrak{so}_{2n}$ respectively.

\begin{theorem}\label{thm:classical}
Let $W$ be an $E'$-stable subspace of $V$ of dimension $k$.
\begin{enumerate}
\item In type $C_n$ ($n \geq 1$) and in type $B_n$ ($n \geq 1$), $W \cap F_{N-k} = 0$.
\item In type $D_n$ ($n \geq 3$), if $W$ is isotropic and $k < n$, then $W \cap F_{2n-k} = 0$.
\end{enumerate}
\end{theorem}

In types $B$ and $C$ the Borel subgroups through $T'$ stabilise isotropic flags $V_1 \subset \dots \subset V_n$ stable under $E'$, completed by the orthogonals $V_{N-k} = V_k^{\perp}$ into complete flags of $V$ stable under $E'$; the longest element of the Weyl group acts by $-1$, and general position of two Borel subgroups is the opposition of these complete flags. So Theorem~\ref{thm:classical}~(1) gives again, by linear algebra, the cases $B_n$ and $C_n$ of Theorem~\ref{thm:general}; the translation is standard, and is formalised only in part (see the end of this section). In type $D$ the steps $k < n-1$ and the subspace $V_{n-1}$ determine the Borel subgroup, and part~(2) says they are transverse to the standard flag; the opposition of the two Borel subgroups is then Theorem~\ref{thm:general}.

\begin{proof}[Proof of Theorem~\ref{thm:classical}]
The proof of Theorem~\ref{thm:main} uses only an operator $S$ preserving $W$ that moves each coordinate one step along a path of coordinates, up to a nonzero factor: a vector of $W$ vanishing on the last $k$ coordinates of the path then vanishes on the whole path.

\emph{Type $C$.} In the basis $e_0,\dots,e_{2n-1}$ the matrix of $E'$ is a cyclic element of type $A_{2n-1}$, with coefficients $\pm a_i$, all nonzero, and Theorem~\ref{thm:main} applies to every $E'$-stable subspace, isotropic or not.

\emph{Type $B$.} Here $E'$ is not invertible: its kernel is the line of $u = a_0 e_0 + a_n e_{2n}$ and its image the hyperplane $\mu = 0$ for a linear form $\mu$. An explicit map $G$ satisfies $G(E'x) = x - \mu(x)\,u$; it inverts $E'$ on every $E'$-stable subspace of $\{\mu = 0\}$ and moves the coordinate $j$ to $j+1$. Let $v \in W \cap F_{N-k}$. If $E'$ is injective on $W$, then $W = E'W \subseteq \{\mu = 0\}$ is $G$-stable, and the path $0, \dots, 2n$ gives $v = 0$. Otherwise $W' = E'W$ has dimension $< k$ and contains $w = G(E'v) = v - \mu(v)\,u$; the path $0, \dots, 2n-1$ gives $w = 0$, so $v = \mu(v)\,u$, and the vanishing of the coordinate $2n$ of $v$ forces $\mu(v) = 0$.

\emph{Type $D$.} The kernel of $E'$ is spanned by $u = a_0 e_0 + a_n e_{2n-1}$ and $u' = a_{n-1} e_{n-1} - a_{n-2} e_n$, its image is $\{\mu = \mu' = 0\}$, and $G(E'x) = x - \mu(x)\,u - \mu'(x)\,u'$. The same two cases, along the paths $1, \dots, n-1, n+1, \dots, 2n-2, 0$ and $0, \dots, n-1, n+1, \dots, 2n-2$, which skip the coordinate $n$ (on the image of $E'$ it is a multiple of the coordinate $n-1$), leave $v = \mu'(v)\,u'$. There isotropy is needed: $\langle u', u' \rangle = -2\,a_{n-1}a_{n-2} \neq 0$, so $v = 0$.
\end{proof}

{\raggedright The statements are \texttt{KostantOppositeTypeC}, \texttt{KostantOppositeTypeB} and \texttt{KostantOppositeTypeD} in \href{\leanrepo/OpenProblems/AbelianVarieties.lean}{\nolinkurl{OpenProblems/\allowbreak AbelianVarieties.lean}}, with the three cyclic elements written as matrices, and they are proved as \texttt{kostantOppositeTypeC}, \texttt{kostantOppositeTypeB} and \texttt{kostantOppositeTypeD} in \href{\leanrepo/Grothendieck/RepresentationTheory/Folder123KostantClassical.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123\allowbreak KostantClassical.lean}}, where \texttt{path\_shift} is the abstract argument and \texttt{cyclicElementC\_mem\_sp}, \texttt{cyclicElementB\_mem\_so}, \texttt{cyclicElementD\_mem\_so} check that the matrices lie in the Lie algebras. The translation from flags to Borel subgroups is discussed at the end of this section.\par}

In type $D$ the middle step is more delicate: a Borel subgroup of $\mathrm{SO}_{2n}$ is given by an isotropic flag $V_1 \subset \dots \subset V_{n-1}$, and the two maximal isotropic subspaces containing $V_{n-1}$ do not behave alike.

\begin{corollary}\label{cor:Dmiddle}
In type $D_n$ ($n \geq 3$), let $B' \supset T'$ be a Borel subgroup with isotropic flag $V_1 \subset \dots \subset V_{n-1}$, and let $L, L'$ be the two maximal isotropic subspaces containing $V_{n-1}$. Exactly one of them meets $F_n$ trivially.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:general}, $B \cap B'$ is a maximal torus $T''$. Take a basis $e_1,\dots,e_n,f_n,\dots,f_1$ of weight vectors of $T''$, with $\langle e_i, f_j\rangle = \delta_{ij}$ and the $e_i$, the $f_i$ isotropic, ordered so that the flag of $B$ is spanned by its initial segments; then $F_n = \langle e_1,\dots,e_n\rangle$, and $B'$, being the Borel subgroup opposite to $B$ through $T''$, has the flag spanned by the final segments, so that $\{L, L'\} = \{\langle f_1,\dots,f_n\rangle, \langle e_n, f_1,\dots,f_{n-1}\rangle\}$. The first meets $F_n$ trivially, the second in the line of $e_n$.
\end{proof}

This also follows, without the explicit basis, from the parity rule for maximal isotropic subspaces (two of them lie in the same family if and only if their intersection has dimension $\equiv n \bmod 2$): $L$ and $L'$ meet in $V_{n-1}$, so they lie in different families, and their intersections with $F_n$ cannot both be $0$. It also follows by linear algebra alone, which is how it is formalised: $V_{n-1}^\perp = L + L'$, and a nonzero isotropic vector of $V_{n-1}^\perp$ outside $V_{n-1}$ lies in exactly one of $L$, $L'$, since otherwise $L + \C l'$ would be isotropic of dimension $n+1$. If both $L$ and $L'$ met $F_n$ trivially, $F_n$, which is isotropic, would meet $V_{n-1}^\perp$ outside $0$ by dimension, in a vector of neither; if nonzero $x \in L \cap F_n$ and $x' \in L' \cap F_n$ existed, $x + x'$ would lie in neither. The steps $k > n$, the orthogonals of the steps $k < n$, are transverse by duality: if $W$ of dimension $k$ meets $F_{N-k}$ in $0$, then $W + F_{N-k} = V$, and $F_k$ is orthogonal to $F_{N-k}$, so $W^\perp \cap F_k = 0$. So part~(2) of Theorem~\ref{thm:classical} and Corollary~\ref{cor:Dmiddle} make the complete flag $V_1 \subset \dots \subset V_{n-1} \subset L \subset V_{n-1}^\perp \subset \dots \subset V_1^\perp$ opposite to the standard flag for exactly one of the two choices of $L$. This is \texttt{kostantOppositeTypeD\_full} in \href{\leanrepo/Grothendieck/RepresentationTheory/Folder123KostantClassical.lean}{\nolinkurl{Folder123KostantClassical.lean}} (with \texttt{orth\_inf\_stdF}, \texttt{xor\_mem} and \texttt{middle\_xor}), which replaces the numerical computation for $n = 3, 4, 5$ of an earlier version.

From these flags to Borel subgroups, the file \href{\leanrepo/Grothendieck/RepresentationTheory/Folder123KostantBorelClassical.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123KostantBorelClassical.lean}} works on rational points, inside the group $G_J = \{g \in \mathrm{GL}_N : g^{\mathsf T} J g = J,\ \det g = 1\}$ of the form $J$ (\texttt{isomGroup}), which is $\mathrm{SO}_{2n+1}$, $\mathrm{Sp}_{2n}$ or $\mathrm{SO}_{2n}$. A complete self-orthogonal flag ($V_{N-k} = V_k^\perp$) transverse to $F_\bullet$ is $bF^-_\bullet$ for an upper triangular $b \in G_J$: the unitriangular matrix of the big cell already preserves the form, below the antidiagonal by its shape and above it by self-orthogonality (\texttt{exists\_isom\_act\_oppFlag}). So the stabiliser of the flag in $G_J$ is opposite to the upper triangular Borel subgroup of $G_J$ (\texttt{isOppositeIn\_of\_transversal}), and Theorem~\ref{thm:classical} and Corollary~\ref{cor:Dmiddle} give \texttt{kostantBorelOppositeTypeB}, \texttt{kostantBorelOppositeTypeC} and \texttt{kostantBorelOppositeTypeD}, the cases $B$, $C$, $D$ of Theorem~\ref{thm:general} on rational points, with the Borel subgroups through $T'$ taken to be the stabilisers of the $E'$-stable self-orthogonal flags (in type $D$, with the $L$ that meets $F_n$ trivially). That they are is not formalised: in type $C$ one inclusion is \texttt{torusC\_le\_stab} ($T'$ fixes every $E'$-stable flag), the other, and both in types $B$ and $D$, where $E'$ has a kernel, are not proved; nor is it formalised that every Borel subgroup is the stabiliser of a complete self-orthogonal flag. The converse, that opposition implies transversality, is proved in $\mathrm{GL}_N$ only; in type $D$ it fails for complete flags, since the two complete flags through $V_{n-1}$ have the same stabiliser in $\mathrm{SO}_{2n}$ and only one of them is transverse to $F_\bullet$. The exceptional types of Theorem~\ref{thm:general} are not formalised.

\section{Computations}\label{sec:checks}

Two computations check Theorem~\ref{thm:general} independently of its proof. They are verifications, not part of the proof. The scripts are in the directory \texttt{computations/kostant} of the repository \texttt{Commutator-IO/grothendieck-project} (commit \texttt{afff89ec}); the Lean files cited in this article are those of \texttt{Commutator-IO/GrothendieckArchivesProofs} at commit \texttt{242c53f} (Lean v4.36.0, Mathlib \texttt{6c9a0a0}).

\paragraph{Type $B$ modulo primes.} The torus $T$ rescales the coefficients of $E'$ (the simple roots form a basis of the characters of the adjoint torus), and $E'$ and $\lambda E'$ have the same centraliser, so all the cyclic elements are conjugate under $T \subset B$ up to a scalar, and it suffices to treat $E_0 = \sum e_{\alpha_i} + e_{-\theta}$. In $\mathfrak{so}_{2n+1}$, $E_0$ satisfies $E_0^{2n+1} = a E_0$ with $a = \pm 2$ and has the $2n+1$ distinct eigenvalues $0$ and the roots of $t^{2n} = a$ on $\C^{2n+1}$. The Borel subgroups through $T'$ correspond to the choices of one eigenvalue in each pair $\pm\mu$, ordered, and opposition with $B$ is the nonvanishing of the minors formed by the last $k$ coordinates of $k$ such eigenvectors, $k \le n$. Modulo a prime $p \equiv 1 \bmod 2n$ in which the eigenvalues stay distinct, all these minors are nonzero for $2 \le n \le 7$ ($8$, $26$, $80$, $242$, $728$ and $2186$ minors, with $p = 73$, $31$, $257$, $151$, $601$ and $631$); a minor nonzero modulo a prime above $p$ is nonzero in characteristic $0$, so this proves the types $B_2$ to $B_7$ (script \texttt{computations/kostant/kostant\_bn.py}).

\paragraph{Finite fields.} For the split adjoint groups of types $A_2$, $B_2$ and $G_2$ over $\mathbf F_q$, with $q \equiv 1 \bmod h$ and $q$ among $7,13,19,31,37$ for $A_2$ and $G_2$ and $5,13,17,29,37$ for $B_2$, the orbits of $G(\mathbf F_q)$ on quadruples number $2$, $4$ and $12$, as the formula $|W|^2/(h\,z\,\varphi(h))$ predicts, and in every orbit $\dim(\operatorname{Lie}B \cap \operatorname{Lie}B') = 2$, the rank (script \texttt{computations/kostant/kostant\_count.py}). This is the case $q \equiv 1 \bmod h$ of Theorem~\ref{thm:general} over these finite fields.

\section{The literature}\label{sec:literature}

We found no source stating Theorem~\ref{thm:general}. Its two ingredients are in print: the element $\tilde z_0 \in \mathfrak t'$ of Lemma~\ref{lem:dual} is in Kostant's Theorem~6.7 \cite{kostant}, and Lemma~\ref{lem:opposite} is B\u{a}libanu's Lemma~4.5 \cite{balibanu}, stated for the Kostant slice but proved for $f + \mathfrak b$. The same paper (Lemma~4.4) shows $G_x \cap B = 1$ for $x$ in the slice, and uses the lemma, in the proof of its Lemma~4.7, to put in the big cell the Borel subgroups through the centraliser of a regular semisimple element of the slice. So the theorem is a short consequence of published results, and we do not claim it is new; we state it because it answers Grothendieck's question for the Borel subgroup defining the cyclic element. We searched arXiv, Crossref and the literature on cyclic elements and Coxeter tori (Kostant's papers of 1959 and 2010, Springer \cite{springer}, Elashvili, Kac and Vinberg on cyclic elements, Brillon and Schechtman, Guest and Ho, Crooks on the Kostant--Toda lattice, B\u{a}libanu); of Kostant's 1959 paper we read pages 1013--1015, 1018 and 1027.

\section{The second question: is there a distinguished class?}\label{sec:second}

\emph{Status of this section.} What follows rests on a description of $\Phi = N(T)\cap N(T')$, the group whose orbits are the classes of quadruples: $|\Phi| = h\,z\,\varphi(h)$, $T \cap N(T')$ cyclic of order $h$ generated by a principal element, and the image of $\Phi$ in $W$ as used in the computations. That description is argued in \cite{problems}, problem \texttt{p:kostant}, and has not been checked by a specialist. Theorem~\ref{thm:odd} and Proposition~\ref{prop:pair} are therefore conditional on it. Theorems~\ref{thm:general}, \ref{thm:main} and~\ref{thm:classical} do not depend on it.

The letter goes on: \q{Is there in any sense a \emph{distinguished} conjugacy class of such quadruples (which should then be, of course, invariant by action of exterior automorphisms)? What are the groups of automorphisms of such quadruples (they are isomorphic to subgroups of the group of exterior automorphisms of $G$)?} We answer the first part negatively in type $A_{2l}$ and give, in the other types we could compute, a canonical pair of invariant classes.

\paragraph{The set of classes.} Fix $T$ and a torus $T'$ in apposition with it; all such pairs are conjugate \cite[Thm~7.3]{kostant}. Let $Q$ and $Q'$ be the sets of Borel subgroups containing $T$ and $T'$, of $|W|$ elements each. The conjugacy classes of quadruples are the orbits of $\Phi = N(T)\cap N(T')$ on $Q \times Q'$; $\Phi$ acts freely, the stabiliser of a quadruple in $G$ being $T \cap T' = 1$, and $|\Phi| = h\,z\,\varphi(h)$, which gives the letter's count (the argument is in \cite{problems}, problem \texttt{p:kostant}). Folder~123 itself goes part of the way. Page~28 has \q{une extension can.\ de $(\mathbb Z/h\mathbb Z)^*$ par $\mu \times \mathfrak z$}, in the page's notation, which gives $\Phi$ the order $h\,z\,\varphi(h)$. Page~30 sketches $T \cap N(D) = \mu_h$, with $D$ the line of the cyclic element, under the heading \q{À prouver}. It writes out $\det(n_j + \delta_{ij}) = \sum n_i + 1 = h$, where $\psi = \sum n_i\alpha_i$ is the highest root. The same page gives $T \cap T' = 0$, \q{car tout élément de $T$ qui centralise $D$ est l'élément neutre}. These are machine readings of 4 December 2026, not checked by a person. So the folder sketches the factor~$h$. A reader checked that no argument for the whole count is written on the leaves, and the full count remains the edition's argument. An automorphism of $G$ can be composed with an inner one so as to normalise $T$ and $T'$, so the group $\operatorname{Out}(G)$ of exterior automorphisms acts on the set of classes. The stabiliser of a quadruple in $\operatorname{Aut}(G)$ meets $G$ trivially, hence maps isomorphically onto the stabiliser of its class in $\operatorname{Out}(G)$: this is Grothendieck's parenthesis, and the groups of automorphisms asked for are these stabilisers.

\begin{theorem}\label{thm:odd}
Let $G = \PGL_n(\C)$ with $n = 2l+1 \ge 3$, of type $A_{2l}$. The outer automorphism of $G$ fixes no class of quadruples. So no class is invariant under $\operatorname{Out}(G)$, and every quadruple has a trivial group of automorphisms.
\end{theorem}

\begin{proof}
Suppose an outer automorphism $\sigma$ fixes a quadruple $(T,B,T',B')$. Then $\sigma^2$ is inner and fixes it, so $\sigma^2 = 1$. Take $T$ diagonal and $B$ upper triangular. The automorphism $\sigma$ acts on $\mathfrak t$ by an automorphism of the root system fixing the chamber of $B$, and not trivially (an automorphism acting trivially on a Cartan subalgebra is inner), so by the flip: $\sigma(\operatorname{diag}(d_1,\dots,d_n)) = \operatorname{diag}(d_n^{-1},\dots,d_1^{-1})$ on $T$. The group $T \cap N(T')$ is cyclic of order $n$ \cite{problems}, generated by a principal element $P' = \operatorname{diag}(\omega^{a(1)},\dots,\omega^{a(n)})$, $\omega = e^{2\pi i/n}$, where $a$ is a bijection from $\{1,\dots,n\}$ to $\mathbb Z/n$, since $P'$ is regular of order $n$. As $\sigma$ normalises $T\cap N(T')$, $\sigma(P') = P'^{\,k}$ for a unit $k$ of $\mathbb Z/n$ with $k^2 = 1$, that is
\[
-a(n+1-i) \equiv k\,a(i) + c \pmod n \qquad (1 \le i \le n)
\]
for some constant $c$ (elements of $\PGL_n$ being defined up to scalars). The involution $i \mapsto n+1-i$ has exactly one fixed point, $n$ being odd; through $a$ it becomes the affine involution $x \mapsto -kx - c$ of $\mathbb Z/n$, which therefore has exactly one fixed point, so $\gcd(k+1, n) = 1$.

On the other side, $T'$ has $n$ eigenlines in $\C^n$, which $P'$ permutes cyclically, as the Coxeter element $\operatorname{Ad}P'|_{\mathfrak t'}$ does; number them by $\mathbb Z/n$ so that $P'$ sends the line $m$ to the line $m-1$. The automorphism $\sigma$ is $x \mapsto J\,{}^t x^{-1} J^{-1}$ up to an inner one; it sends $T'$ to itself and so permutes its eigenlines, through a bijection $\pi$, the line $m$ going to $J$ applied to the line of $(\C^n)^*$ that vanishes on the other eigenlines. From $\sigma(P') = P'^{\,k}$ one gets $\pi(m-1) = \pi(m) - k$, so $\pi(m) = km + e$. A Borel subgroup $B' \supset T'$ is the stabiliser of the flag spanned by the eigenlines in an order $(m_1,\dots,m_n)$, and $\sigma(B')$ is that of the flag of the eigenlines in the order $(\pi(m_n), \dots, \pi(m_1))$, by duality. So $\sigma(B') = B'$ means $\pi(m_{n+1-i}) = m_i$ for all $i$: the involution $x \mapsto kx + e$ is conjugate to $i \mapsto n+1-i$, and has exactly one fixed point, so $\gcd(k-1, n) = 1$.

Now $n$ divides $k^2 - 1 = (k-1)(k+1)$, a product of two numbers prime to $n$, which is impossible for $n > 1$.
\end{proof}

The arithmetic of this proof is formalised as \texttt{outer\_fixes\_no\_class} in \href{\leanrepo/Grothendieck/RepresentationTheory/Folder123KostantOuter.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123KostantOuter.lean}}, with the indices running from $0$ to $n-1$: from the relation $\sigma(P') = \lambda P'^{\,k}$ on the diagonal entries (\texttt{congruence\_of\_diag}), a permutation $\pi$ of the eigenlines with $\pi(x+1) = \pi(x) + k$ (\texttt{affine\_of\_step}) and $\pi(m_{n-1-i}) = m_i$, it derives a contradiction (\texttt{isUnit\_sub\_one}, \texttt{no\_affine\_pair}); there $k^2 = 1$ follows from the congruence, without $\sigma^2 = 1$. The group theory that produces these data, the description of $T \cap N(T')$ included, is not formalised.

In type $A_{2l+1}$ the same argument gives no contradiction, and the outer automorphism does fix classes (the table below).

\paragraph{A canonical pair of classes.} Let $P_B = \exp(2\pi i\rho_B^\vee/h)$ be the principal element of $T$ defined by $B$. Say that $B$ is \emph{adapted} to $T'$ if $P_B$ normalises $T'$, that is, if $T'$ is the centraliser of a cyclic element relative to $B$, as in Section~\ref{sec:general}. Then $c' = \operatorname{Ad}P_B|_{\mathfrak t'}$ is a Coxeter element of the Weyl group of $T'$, the cyclic element $E'$ spans its eigenline for $e^{2\pi i/h}$, and the real and imaginary parts of $E'$, in the real form of $\mathfrak t'$ on which the roots are real, span its Coxeter plane. They are linearly independent when the rank is at least~$2$: then $h \ge 3$, the eigenvalue $e^{2\pi i/h}$ of the real operator $c'$ is not real, and the real and imaginary parts of an eigenvector for it span a plane on which $c'$ acts as the rotation through $2\pi/h$. In rank~$1$, $h = 2$, $c' = -1$ and $E'$ is real up to a scalar, so there is a Coxeter line, not a plane. Say that $B' \supset T'$ is a \emph{Coxeter Borel subgroup} if its positive roots are $\{\beta : \operatorname{Re}(\mu\,\beta(E')) > 0\}$ for some $\mu \in \C^\times$, that is, if its chamber meets the Coxeter plane.

\begin{proposition}\label{prop:pair}
Suppose the rank is at least $2$. The quadruples with $B$ adapted to $T'$ and $B'$ a Coxeter Borel subgroup form exactly two conjugacy classes $D_+$ and $D_-$. Changing the sign of $e_{-\theta}$ in the definition of $E'$ exchanges them. If an exterior automorphism, written as a pinned automorphism $\delta$, satisfies $\delta(e_{-\theta}) = \varepsilon\,e_{-\theta}$, it fixes $D_+$ and $D_-$ when $\varepsilon = 1$ and exchanges them when $\varepsilon = -1$.
\end{proposition}

\begin{proof}
The adapted Borel subgroups are those with $P_B$ a generator of the cyclic group $T \cap N(T')$; there are $z\,\varphi(h)$ of them, $z$ for each generator, and the image of $\Phi$ in $W$, of the same order, permutes them freely, hence simply transitively. So every class of the statement has a representative with $B$ fixed, and two such representatives differ by an element of $\Phi \cap T = \langle P_B \rangle$, which acts on $\mathfrak t'$ by $c'$. Since the rank is at least~$2$, the Coxeter plane is a plane; it meets exactly $2h$ chambers, and $c'$ acts on them as the rotation through $2\pi/h$ (Steinberg's description of the Coxeter plane, see \cite[\S3.17--3.19]{humphreys}; the computation below confirms the number $2h$ in every case); $\langle c'\rangle$, of order $h$, acts freely, so there are $2h/h = 2$ orbits, which are the two classes. Replacing $\mu$ by $\mu e^{i\pi/h}$ moves a chamber to the next one in the other orbit. Replacing $e_{-\theta}$ by $-e_{-\theta}$ replaces $E'$, up to conjugation by $T$, by $\lambda E'$ with $\lambda^h = -1$, a rotation through an odd multiple of $\pi/h$, which exchanges the orbits. For $\delta$, the composite $\psi = \operatorname{Ad}(t)\circ\delta$ with $t = \exp(\log\lambda\cdot\rho^\vee)$, $\lambda^h = \varepsilon$, fixes $T$ and $B$, sends $E'$ to $\lambda E'$, hence $T'$ to itself, and maps the chamber of $\mu$ to that of $\mu\lambda$: a rotation through an even multiple of $\pi/h$ if $\varepsilon = 1$, and through an odd one if $\varepsilon = -1$.
\end{proof}

The hypothesis on the rank is where the count of chambers comes from, and it is needed. In type $A_1$ the Coxeter line meets the two chambers of $\mathfrak t'$, which $c' = -1$ exchanges: there is a single orbit, so $D_+ = D_-$, in agreement with the number of classes of quadruples, $|W|^2/(h\,z\,\varphi(h)) = 4/(2\cdot 2\cdot 1) = 1$. Versions~1 and~2 omitted the hypothesis; it was pointed out in hexagon:2612.01512 \cite{alderliefste01512}.

The sign $\varepsilon$ is $-1$ in type $A_{2l}$ and $+1$ in type $A_{2l+1}$: writing $e_\theta = [\dots[[e_{\alpha_1}, e_{\alpha_2}], e_{\alpha_3}], \dots, e_{\alpha_r}]$, the diagram automorphism reverses the order of the brackets, which costs $(-1)^{r-1}$ (checked numerically up to $r = 6$). We computed $\varepsilon = 1$ for all the exterior automorphisms of $D_4$ (the group $S_3$) and for that of $D_5$; we did not compute $E_6$. So in types $A_{2l+1}$, $D_4$, $D_5$, and trivially in types $B$, $C$, $F_4$, $G_2$, which have no exterior automorphism, $D_+$ and $D_-$ are two classes invariant under $\operatorname{Out}(G)$, whose groups of automorphisms are the whole of $\operatorname{Out}(G)$; in type $A_{2l}$ they are exchanged, as Theorem~\ref{thm:odd} requires. They are distinguished as a pair: which of the two is singled out depends on the sign of $e_{-\theta}$, which a pinning does not fix, in line with Grothendieck's own remark that the cyclic line is \q{définie au signe près} (folder~123, p.~34). The same page ends: \q{Le groupe des automorphismes extérieurs $E$ de $G$ y opère via son action par $\pm 1$ sur $\mathfrak g_{-\psi}$}, with $\psi$ the highest root. This is his own form of the sign~$\varepsilon$. It is a machine reading of 4 December 2026, not checked by a person, and the words that follow are doubtful.

\paragraph{Computations.} A computation in the adjoint representation (floating point, the outcome being combinatorial) lists the orbits of $\Phi$ on $Q\times Q'$, taking for $\Phi$ the fibre product over $(\mathbb Z/h)^*$ of the elements of $W$ multiplying $P_B$ to a power and of those of the Weyl group of $T'$ normalising $\langle c'\rangle$, and the action of $\operatorname{Out}(G)$ (script \texttt{computations/kostant/kostant\_quadruples.py}). The number of orbits is the letter's in every case, and the pair $D_\pm$ has two classes in every case. The classes fixed by the exterior automorphisms are:
\begin{center}\small
\begin{tabular}{lrrl}
type & $h$ & classes & classes fixed by the exterior automorphisms\\
\hline
$A_2$ & 3 & 2 & 0\\
$A_3$ & 4 & 18 & 8\\
$A_4$ & 5 & 144 & 0\\
$A_5$ & 6 & 7200 & 192\\
$A_6$ & 7 & 86400 & 0\\
$D_4$ & 6 & 768 & 96 by each transposition of $S_3$, 12 by each $3$-cycle\\
$D_5$ & 8 & 28800 & 2304\\
\end{tabular}
\end{center}
In the types where invariant classes exist, there are many of them, so invariance alone does not single one out; the pair $D_\pm$ is the canonical candidate. We did not search the literature for this question beyond the sources of Section~\ref{sec:literature}.

\section{What is open}\label{sec:open}

The sign $\varepsilon$ for $E_6$, and a uniform proof that $\varepsilon = 1$ outside $A_{2l}$; a choice between $D_+$ and $D_-$ that does not depend on the sign of $e_{-\theta}$, if there is one; and a proof of the fibre-product description of $\Phi$ used in the computations, which rests on the argument of \cite{problems}, not checked by a specialist. Folder~123 sketches only the factor~$h$ of $|\Phi|$ (p.~30) and states the extension of p.~28; the full count remains the edition's argument.

\subsection*{Declaration}
This note and the Lean file it describes were drafted with a language model (Claude, Anthropic) from the edition's registers. No part has been checked by a human specialist: the independent checks are the Lean proofs and the computations of Section~\ref{sec:checks}, which can be rerun from the commits given there. The author received no funding for this work.


\begin{thebibliography}{9}
\bibitem{kostant} B.~Kostant, The principal three-dimensional subgroup and the Betti numbers of a complex simple Lie group, \emph{Amer.\ J.\ Math.} 81 (1959), 973--1032.
\bibitem{alderliefste01512} Alderliefste (AI-produced research programme; checked by no human, by its own statement), Grothendieck's split normalizer for Kostant's tori in apposition has a power of two conjugacy classes of multiplier sections, Hexagon preprint \href{https://hexagonmath.org/2612.01512v1}{2612.01512v1}, 2026.
\bibitem{alderliefste01515} Alderliefste (AI-produced research programme; checked by no human, by its own statement), Every Borel pair through Kostant's tori in apposition is opposite exactly in types $A_{p-1}$ for prime $p$, $B_2$ and $G_2$, Hexagon preprint \href{https://hexagonmath.org/2612.01515v1}{2612.01515v1}, 2026.
\bibitem{balibanu} A.~B\u{a}libanu, The partial compactification of the universal centralizer, \emph{Selecta Math.\ (N.S.)} 29 (2023), paper 85; arXiv:1710.06327.
\bibitem{brillon} L.~Brillon and V.~Schechtman, Coxeter element and particle masses, \emph{Selecta Math.\ (N.S.)} 22 (2016), 2591--2627; arXiv:1612.04133.
\bibitem{guestho} M.~Guest and N.-K.~Ho, Kostant, Steinberg, and the Stokes matrices of the tt*-Toda equations, arXiv:1802.01126.
\bibitem{humphreys} J.~E.~Humphreys, \emph{Reflection groups and Coxeter groups}, Cambridge Univ.\ Press, 1990.
\bibitem{kostant2010} B.~Kostant, Experimental evidence for the occurrence of $E_8$ in nature and the radii of the Gosset circles, arXiv:1003.0046.
\bibitem{springer} T.~A.~Springer, Regular elements of finite reflection groups, \emph{Invent.\ Math.} 25 (1974), 159--198.
\bibitem{problems} M.~Hua, Open questions from Grothendieck's Montpellier notes: thirteen statements a formalisation could not reach, problem \texttt{p:kostant}; Part~2 of Hexagon preprint \href{https://hexagonmath.org/2611.00125v3}{2611.00125v3}, 2026.
\end{thebibliography}
\end{document}